\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Count realisation and interval-count descent for labelled matroid bases},pdfauthor={Robert Barritz},pdfsubject={Matroid basis proximity over arbitrary abelian groups},pdfkeywords={matroid, proximity, group labeling, represented matroid, basis exchange, 2-sum}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\1}{\mathbf 1}
\newcommand{\F}{\mathbb F}

\title{Count realisation and interval-count descent for labelled matroid bases}
\author{Robert Barritz\\[3pt]{\small Prepared with substantive AI assistance}}
\date{Preprint --- Version 2 --- 20 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Sharp proximity for group-labelled matroid bases is already known,
without a bound on the number of element labels. We study explicit
count-realisation and interval-count constructions for restricted label
partitions. In represented matroids, lower-bounded transport produces
count cubes with at most five fibres. A source-coloured Fitting
decomposition treats mixed fibres, and three-by-three transport yields
a strict-descent procedure from a supplied avoiding basis. Singleton-port
constructions glue these count witnesses along degree-three trees of
represented two-sum factors, even when the representation fields differ.
The selected physical exchanges need not themselves be bases; actual
bases realise their counts. The resulting proximity conclusions are
applications and alternative proofs of known existence results. The
contribution is the specified constructions and descent mechanism,
not a new universal or restricted proximity bound. All arguments retain
torsion in the label group.
\end{abstract}

\noindent\textbf{Assurance status.}
The constructive results are provisional analytical claims. Their written
arbitrary-rank proofs have received AI proof audits, and bounded exact
checks cover exact count feasibility, support-cycle criteria and small
graphic count-word, torsion and sign controls. They do not test all
transport, Fitting or gluing constructions. Fresh checks cover the revised source
and the regression controls. No qualified human mathematical proof
examination or complete proof-assistant verification is recorded; those
stronger forms of assurance remain missing.

\section{Introduction and principal results}
Let $M$ be a finite matroid on $E$, and let $\psi:E\to\Gamma$ label its
elements in an abelian group. For $S\subseteq E$, write
\[
 \psi(S)=\sum_{e\in S}\psi(e),\qquad
 L_\psi(S)=\{\psi(e):e\in S\}.
\]
The first notation denotes a group sum; the second denotes the set
of distinct labels occurring on $S$.
A basis $Y$ is \emph{$F$-avoiding} when $\psi(Y)\notin F$. For bases
$X,Y$, use the one-sided exchange distance
\[d(X,Y)=|X\setminus Y|=|Y\setminus X|.\]
The proximity problem asks whether an avoiding basis must occur within
$|F|$ exchanges of each specified basis. Chen's original
Theorem~1.1~\cite{Chen2026}, specialized to one label constraint,
proves this for every representable matroid over any field, without
restricting the element-label palette. Bhardwaj supplies an alternative
proof~\cite{Bhardwaj2026}. Liu--Oki--Xu's Theorem~1~\cite{LiuOkiXu2026},
with zero costs, gives the existence statement for every finite matroid.
The conjecture and its initial cases were studied by H\"orsch,
Imolay, Mizutani, Oki and Schwarcz \cite{HIMOS}. Garamv\"olgyi,
Mizutani, Oki, Schwarcz and Yamaguchi proved the cases with at most
four forbidden sums and the sparse-paving case \cite{GMOSY}.

The proximity conclusions of Theorems~\ref{thm:five} and~\ref{thm:six}
below are thus previously known consequences of Chen's theorem.
Theorem~\ref{thm:tree}'s existence conclusion is also subsumed by
Liu--Oki--Xu, including when the factors use different fields.
We retain these statements to explain what the count constructions
deliver. No priority or independent-discovery assertion is made here
without a separate evidentiary chronology.

For the explicit constructions we restrict the number of \emph{distinct element labels}
$|L_\psi(E)|$. This parameter differs from $|F|$, and our results allow
$F$ to be arbitrarily large. No identification of group elements with
scalars in a representation field is made.

\begin{theorem}[Five element values]\label{thm:five}
Let $M$ be represented over any field, let $|L_\psi(E)|\le5$, and let
$X$ be any specified basis. If an $F$-avoiding basis exists, then an
$F$-avoiding basis $Y$ exists with $d(X,Y)\le |F|$.
\end{theorem}

\begin{theorem}[Six element values with one small side]\label{thm:six}
Let $M$ be represented over any field and let $|L_\psi(E)|\le6$.
If $|L_\psi(X)|\le3$ or $|L_\psi(E\setminus X)|\le3$, then the conclusion
of Theorem~\ref{thm:five} holds.
\end{theorem}

The algorithmic consequence has a different hypothesis.
\begin{theorem}[Constructive three-by-three descent]\label{thm:algorithm}
Suppose $M$ is represented and both $|L_\psi(X)|$ and
$|L_\psi(E\setminus X)|$ are at most three. Given an avoiding basis $Y$,
one can obtain an avoiding basis within distance $|F|$ of $X$ by at
most $\max(0,d(X,Y)-|F|)$ strict descent iterations. Each iteration
uses one interval-count construction and one actual basis realization.
\end{theorem}
Exact arithmetic and zero testing in the representation field, and exact
group addition and equality, are assumed for this procedure.
The procedure is finite and effective under these exact-arithmetic
assumptions; no polynomial or fixed-parameter running-time bound is
claimed. It neither decides whether an avoiding basis exists nor asserts the
same arbitrary-input algorithm under the broader one-small-side
hypothesis of Theorem~\ref{thm:six}.

Our last theorem uses a specified finite 2-sum tree. Physical grounds
of different factors are disjoint. Each tree edge has a distinct
virtual port at each endpoint; these ports are deleted in forming
the 2-sum and receive no group labels.
\begin{theorem}[Three-value factors on a degree-three tree]\label{thm:tree}
Let $M$ be a well-defined iterated 2-sum on a finite tree of represented
matroids $N_i$, whose representation fields may differ. Suppose every
node has degree at most three, every initial port is neither a loop nor
a coloop, and the physical ground $P_i$ of each factor uses at most
three label values. Then every specified physical basis $X$ has an
$F$-avoiding basis within distance $|F|$, whenever an avoiding basis
exists. There is no bound on factor rank, tree size, or $|L_\psi(E)|$.
\end{theorem}

The proofs below are arbitrary-rank arguments. Finite checks in the
supplement are corroboration, not premises. The relevant distinction
from the cited proximity theorems is the prescribed count realisation,
interval-count words, port-preserving gluing, and the particular
descent procedure, rather than the existence bound alone.
This distinction does not by itself clear novelty of those mechanisms.
The constructions do not establish physical subsequence-interchange
orderings, attachment coverage, or graphic SIBO.

\paragraph{Proof strategy.}
A nearest avoiding pair has a count-unique root. We seek a formal word
whose interval counts, rather than necessarily its physical exchanged
sets, are realised by bases. The exact rank criterion in
Lemma~\ref{lem:counts} turns this task into transport inequalities.
Strict forward flows handle five fibres; one exceptional complementary
pair of inequalities is handled by an alternating order. Fitting
elimination removes mixed fibres, and singleton coordinates preserve
ports during tree gluing. Finally the usual prefix-sum collision
argument converts such a word into proximity or strict descent.

\section{Count witnesses and the nearest avoiding pair}
Let $A,B$ be disjoint complementary bases of rank $r$ on $A\cup B$.
For a partition $C_1,\ldots,C_c$ write
\[ f_i(D)=|D\cap C_i|,\qquad E_S=\bigcup_{i\in S}C_i.\]
The root $B$ is \emph{count-unique} if no other basis has $f(B)$.
A formal pairing is an arbitrary bijection from $A$ to $B$, written
$(a_i,b_i)_{i=1}^r$. Selecting the pairs indexed by $I$ gives the formal
count of $(B\setminus\{b_i:i\in I\})\cup\{a_i:i\in I\}$.
A \emph{count cube} means every selected-subset count is realized by
an actual basis. An \emph{interval-count word} is an ordering of the
pairs with this property for every contiguous block. A nonempty block
is useful when its witness is an actual basis other than $B$.
The selected physical set itself need not be a basis.

\begin{lemma}[Exact count feasibility]\label{lem:counts}
Nonnegative integers $x_i$ with $\sum_i x_i=r$ occur as basis counts
if and only if
\[\sum_{i\in S}x_i\le \rk_M(E_S)\quad\text{for every }S\subseteq[c].\tag{CF}\]
\end{lemma}
\begin{proof}
This is the partition-quota specialization of the classical matroid
intersection criterion \cite{Edmonds1979}. The shortest-exchange argument
below is included for completeness; see also \cite{Cunningham1986}.
Necessity is immediate. For sufficiency, choose a basis $D$ minimizing
$\sum_i|x_i-f_i(D)|$. Draw an arc from the fiber of $a\notin D$ to
that of $b\in D$ when $D-b+a$ is a basis. If no excess fiber is
reachable from a deficient one, let $S$ be all reachable fibers.
No arc leaves $S$, so every element of $E_S\setminus D$ lies in
$\cl(D\cap E_S)$. Thus $\rk(E_S)=|D\cap E_S|<x(S)$, contradicting
(CF). Take a shortest deficient-to-excess fiber path instead. Choose
physical exchanges $(a_i,b_i)$ along it. They have distinct endpoints.
No fundamental circuit of $a_i$ contains a selected $b_j$ with $j>i$,
as that would shorten the path. Contract $D\setminus\{b_i\}$.
In this contraction $a_i$ lies in the span of $b_1,\ldots,b_i$ but
outside the span of its predecessors. Induction shows that the
successive $a$-prefixes span the corresponding $b$-prefixes. All chosen
$a_i$ therefore replace the $b_i$ as a basis. Intermediate fiber
counts are unchanged, and the deficient and excess endpoints improve
the objective by two, a contradiction.
\end{proof}

\begin{lemma}[Count uniqueness and the color support graph]\label{lem:dag}
For any matroid on $A\cup B$, put an arc $i\to j$ when some
$a\in A\cap C_i$, $b\in B\cap C_j$ satisfy $B-b+a\in\mathcal B(M)$.
Then $B$ is count-unique if and only if this digraph has no directed
cycle, including loops.
\end{lemma}
\begin{proof}
On a shortest directed cycle choose one exchange per arc. No other
selected fundamental incidence exists: a loop or chord would give a
shorter cycle. Contract all unselected root elements. Each chosen
outside element is now parallel to its chosen root element, so all
replacements together give a different basis of the same counts.
Conversely, for a same-count basis $D\ne B$, Hall's condition matches
$D\setminus B$ to $B\setminus D$ by fundamental incidences. Indeed,
for $S\subseteq D\setminus B$, the span of
$(B\cap D)\cup N(S)$ contains $S$, while $(B\cap D)\cup S$ is
independent. Thus $|N(S)|\ge|S|$. The resulting nonempty arc multiset
is balanced at every fiber and contains a directed cycle.
\end{proof}

When count uniqueness holds, order the fibers so all arcs go strictly
forward. Each fiber is independent in $M$, and its complement spans
$M$. To see this, every $A\cap C_i$ lies in $\cl(B\setminus C_i)$;
an independent set in that flat extends to its basis, which together
with $B\cap C_i$ is independent. The complement spans because it
spans all of $A$. Apply the same argument in the dual, rooted at $A$.
Every fiber is also dual-independent and its complement dual-spans.

\begin{lemma}[Nearest-pair reduction]\label{lem:nearest}
Choose an avoiding $Y$ nearest to $X$. Put $C=X\cap Y$ and
$N=(M|(X\cup Y))/C$. Its complementary bases $A=X\setminus Y$ and
$B=Y\setminus X$ have rank $r=d(X,Y)$. Every basis of $N$ other than
$B$ lifts to a basis strictly nearer $X$ and has sum in $F-\psi(C)$.
In particular $B$ has a unique basis sum and is count-unique for the
actual label partition. If a useful interval-count word exists, then
$r\le|F|$.
\end{lemma}
\begin{proof}
The prefix-collision mechanism is the one in
\cite[Lemma 2.4]{GMOSY}, following \cite[Remark 5.16]{HIMOS}.
Here the witnesses need only realise counts, relaxing the SI premise.
A nonroot rank-$r$ basis contains an $A$ element, proving the distance
claim. Write $g_i=\psi(a_i)-\psi(b_i)$ for the formal word. Its $r$
nonempty prefix sums $\psi(B)+\sum_{i\le t}g_i$ are sums of actual
nonroot bases, hence forbidden. If two coincide, the intervening
nonempty interval has an actual nonroot witness at $\psi(B)$, a
contradiction. Thus there are $r$ distinct forbidden values. No
division, ordering of $\Gamma$, or torsion-free assumption is used.
\end{proof}

\begin{lemma}[Two source classes]\label{lem:two}
For any matroid, if $A=X_1\cup X_2$ is partitioned into at most two
classes, there exists a formal pairing with a count cube that retains the unselected
root elements physically. Every nonempty selection has a nonroot
witness. The classes of $B$ can be arbitrary.
\end{lemma}
\begin{proof}
Multiple symmetric exchange supplies $S\subseteq B$, $|S|=|X_1|$,
such that $(B\setminus S)\cup X_1$ and $S\cup X_2$ are bases
\cite[Theorem 1.1]{OS}. Pair $X_1$ to $S$ and $X_2$ to $B\setminus S$.
For removed targets $Y$, put $k_1=|Y\cap S|$ and $k_2=|Y\setminus S|$.
In $M/(B\setminus Y)$, the ranks of $X_1,X_2$ are at least $k_1,k_2$:
delete the $k_2$ or $k_1$ appropriate root elements from the two
displayed bases. Their union spans the contraction. Restrict that
contraction to $A$ and apply Lemma~\ref{lem:counts}; it gives a completing
source set with exactly those two counts.
Adding $B\setminus Y$ gives the required basis, which is nonroot if
$Y\ne\varnothing$. This uses multiple exchange, not serial exchange.
\end{proof}

\section{Five fibers: lower-bounded transport}
Assume now that $M$ is represented over $\F$ and $B$ is count-unique.
Index the fibers $0,\ldots,c-1$ in support order. Set
$a_i=|A\cap C_i|$, $b_i=|B\cap C_i|$, $n_i=a_i+b_i$.
Normalize a representation as $[I_B\mid D_A]$. The invertible matrix
$D$ has block $(B_j,A_i)$ zero unless $i<j$.
For $i<j$ define
\[ d_{ij}=n_i+n_j-\rk(C_i\cup C_j),\quad
 e_{ij}=r-\rk(E\setminus(C_i\cup C_j)),\quad
 \ell_{ij}=\max(d_{ij},e_{ij}).\]
Both deficiencies are nonnegative: $d_{ij}$ is a nullity and
$e_{ij}$ is a rank deficit. A strict forward formal flow $x_{ij}$ with row totals
$a_i$, column totals $b_j$ has maximal selected-subset count
$n_i+n_j-x_{ij}$ on two fibers, and $r-x_{ij}$ on their complement.
If $c\le5$, these and the automatic singleton/complement inequalities
exhaust all unions. Consequently
\[x_{ij}\ge\ell_{ij}\quad(i<j)\tag{LB}\]
is sufficient for a full count cube.

\begin{lemma}[Mixed primal/dual capacities]\label{lem:capacities}
For any number of ordered fibers,
\[\sum_{j>i}\ell_{ij}\le a_i,\qquad
  \sum_{i<j}\ell_{ij}\le b_j,\tag{RC}\]
and for every boundary $k$,
\[\sum_{i<k<j}\ell_{ij}\le
      \sum_{i<k}a_i-\sum_{j\le k}b_j.\tag{FH}\]
\end{lemma}
\begin{proof}
Project primal dependencies on $C_i\cup C_j$ to their $A_i$
coefficients. The $B_i$ coefficients vanish by strict support, and
injectivity follows because $A_j\cup B_j$ is independent. The resulting
space $U_{ij}\subseteq\F^{A_i}$ has dimension $d_{ij}$.
For fixed $i$ these spaces are jointly direct. In a relation
$\sum_j u_j=0$, sum the defining dependencies. At the smallest head
$j$, only its own $B_j$ coefficient can survive; it is therefore zero.
Its defining relation is then among $A$ columns, forcing $u_j=0$.
Remove it and continue.

Using the dual representation $[-D^T\mid I_A]$, project dual
dependencies on the same two fibers to $A_i$. This gives spaces
$V_{ij}$ of dimension $e_{ij}$, jointly direct for fixed $i$: a zero
sum leaves a dependency among dual-basis $B$ columns, and each remaining
relation is in a dual-independent fiber. For $j\ne j'$, $U_{ij}$ and
$V_{ij'}$ are orthogonal under the coordinate pairing on $A_i$, since
the physical primal and dual relation supports intersect only there.
Choose the primal or dual space of larger dimension at each head.
Here the dimension argument is between a space and its dual, rather
than a claim of directness across the two types. If $J_U$ is the set
of chosen primal heads and $J_V$ the remaining heads, put
\[
 U=\bigoplus_{j\in J_U}U_{ij},\qquad
 V=\bigoplus_{j\in J_V}V_{ij}.
\]
Directness holds within each type. Cross-head orthogonality gives
$V\subseteq U^\perp$ under the nondegenerate coordinate pairing,
so $\dim U+\dim V\le a_i$. This is the sum of the selected
$\ell_{ij}$, proving the row bound. Duality
and reversed order prove the column bound.

For (FH) put $S=A_{<k}$, $T=A_{\ge k}$, $J=B_{>k}$, $P=B_{\le k}$.
The block $D[P,S]$ has full row rank, and
\[K=\ker D[P,S],\quad h=\dim K=|S|-|P|,\quad
 D_S(K)\oplus\spn(D_T)=\F^J.\]
Let $K^*$ be the annihilator of $\spn(D_T)$ in the dual of $\F^J$.
Then $(u,w)\mapsto\langle D_Su,w\rangle$ is a nondegenerate pairing
of the two $h$-dimensional spaces. For $i<k<j$, embed $U_{ij}$ into
$K$. Project a dual relation instead to its $B_j$ coefficient, obtaining
$W_{ij}\subseteq K^*$ of dimension $e_{ij}$. Injectivity uses dual
independence of $A_i\cup B_i$. These $W$ spaces are jointly direct:
for a fixed $j$ this is the preceding directness argument in the dual,
and different $j$ have disjoint coordinates. The $U$ spaces are jointly
direct as well. We spell out why distinct crossing edges pair to zero.
Let $u\in U_{ij}$ be represented by a primal relation on $C_i\cup C_j$,
and let $w=y_{B_{j'}}\in W_{i'j'}$ come from a dual relation
$(y,D^Ty)$ supported on $C_{i'}\cup C_{j'}$.
Their pairing is $\langle D[J,A_i]u,y_{B_{j'}}\rangle$.
If $i\ne i'$, the dual relation makes this equal to
$-\langle D[B_{i'},A_i]u,y_{B_{i'}}\rangle$.
The primal relation at $B_{i'}$ makes this zero: its $B_j$ unit
coefficients miss $B_{i'}$, and $D[B_{i'},A_j]=0$ since $i'<k<j$.
If $i=i'$ but $j\ne j'$, write the other primal coefficients as
$\mu\in\F^{A_j}$. At $B_{j'}$ that relation gives
$D[B_{j'},A_i]u=-D[B_{j'},A_j]\mu$.
The dual relation vanishes on $A_j$; its $B_i$ term is zero by
strict support. Pairing this equality with $y_{B_{j'}}$ again gives zero.
Both the primal and dual relations are thus used in the cross-edge claim. Choose the larger primal or dual
space on each edge. The selected primal sum and selected dual sum are each direct;
the latter annihilates the former because their edge index sets are
disjoint. Nondegeneracy bounds the sum of these two dimensions by $h$,
exactly (FH). No identification of the two spaces as one direct sum
is needed.
\end{proof}

Subtract the lower bounds from the desired flow. The residual supplies
and demands are nonnegative by (RC) and have equal totals. On the
strict Ferrers graph $i<j$, the prefix Hall condition is precisely (FH):
the supply in rows $i<k$ covers demand in columns $j\le k$.
Processing columns in increasing order therefore constructs an
integer residual flow. Restoring the lower bounds proves (LB).
For $c\le5$ every formal subset count satisfies (CF). A nonempty
selection of strictly forward arcs cannot have zero count divergence:
a strictly increasing integer potential on the fibers has strictly
negative change from target to source. All its count witnesses are
nonroot. Lemma~\ref{lem:nearest} proves Theorem~\ref{thm:five}.

\begin{remark}[The full-cube boundary is real]\label{rem:k4}
In the graphic matroid of $K_4$, take
$A=(01,12,23)$ and $B=(02,03,13)$ with six distinct element labels.
Every bijection fails a count-cube test. In the six respective
zero-based $B$-index permutations
$(012),(021),(102),(120),(201),(210)$, bad selected $A$ sets are
$\{01\},\{01\},\{23\},\{01,12\},\{12,23\},\{01,12\}$;
the resulting sets contain triangles. Distinct labels make those counts
unique physical subsets. This refutes the six-label full-cube
mechanism, not six-label proximity. The next section uses intervals.
\end{remark}

\section{The three-by-three interval kernel}
Let $A=A_1\cup A_2\cup A_3$ and $B=B_1\cup B_2\cup B_3$, regarded as
six disjoint formal classes; empty classes are permitted. No root
uniqueness hypothesis is needed in this section. Put
\[V=R_1\oplus R_2\oplus R_3=P_1\oplus P_2\oplus P_3,\]
where $R_i=\spn A_i$, $P_j=\spn B_j$, of dimensions $a_i,b_j$.
Let $Q_i$ and $\Pi_j$ be the respective projections, and put
\begin{align*}
 \rho_{ij}&=\rk(\Pi_j|R_i),&\sigma_{ij}&=\rk(Q_i|P_j),\\
 d_{ij}&=\dim(R_i\cap P_j),&e_{ij}&=\dim(R_i^\vee\cap P_j^\vee),\\
 \ell_{ij}&=\max(d_{ij},e_{ij}),&h_{ij}&=\min(\rho_{ij},\sigma_{ij}).
\end{align*}
Here $R_i^\vee$ annihilates the other $R$ groups, and similarly for
$P_j^\vee$. Projection injections give $\ell_{ij}\le h_{ij}$.
A transport $x$ with row totals $a$ and column totals $b$ gives a full
count cube exactly when
\[\ell_{ij}\le x_{ij}\le h_{ij}.\tag{3T}\]
Indeed, mixed pairs and complementary four-class unions give the lower
bounds. The complementary triples
$U=(A\setminus A_i)\cup B_j$ and $U^c=A_i\cup(B\setminus B_j)$ give
$x_{ij}\le\sigma_{ij}$ and $x_{ij}\le\rho_{ij}$, respectively.
The other unions are automatic. This accounts for all 64 unions.

\begin{lemma}[Only one rectangle can fail]\label{lem:rectangle}
There is an integer transport satisfying all the lower bounds in
(3T) and all upper bounds except possibly at one cell. If an upper
bound is exceeded, the two corresponding complementary triple
capacities above the root count are both positive.
\end{lemma}
\begin{proof}
The same mixed primal/dual orthogonality as above proves the row and
column lower capacities. Set
\[\alpha_i=a_i-\sum_j\ell_{ij},\quad
 \beta_j=b_j-\sum_i\ell_{ij},\quad
 m=\sum_i\alpha_i=\sum_j\beta_j,\quad u_{ij}=h_{ij}-\ell_{ij}.\]
The bounded transport Hall inequalities are
\[u(I,K)\ge\alpha(I)+\beta(K)-m.\tag{H}\]
They hold whenever $I$ or $K$ is a singleton. Here are the necessary
dimension details. On $R_i$, $\sum_j Q_i\Pi_j=\operatorname{Id}$ and
\[\rk(Q_i\Pi_j|R_i)\le
 \min\bigl(h_{ij},\ b_j-\sum_{p\ne i}\ell_{pj}\bigr).\tag{P}\]
For the second bound choose, at every other row $p$, its larger primal
cell $R_p\cap P_j$ or dual cell $R_p^\vee\cap P_j^\vee$. The former
lies in the kernel of $Q_i|P_j$; the latter annihilates
$\Pi_j(R_i)$. Directness holds among the selected primal spaces and among the
selected dual spaces separately; the selected dual sum annihilates
the selected primal sum. If their dimensions are $u$ and $v$, then
$\Pi_j(R_i)$ lies in the annihilator of the dual sum, of dimension
$b_j-v$. The selected primal sum lies in that annihilator and in
$\ker Q_i$, so the effective quotient has dimension at most $b_j-v-u$.
This gives the second bound in (P). Rank
subadditivity of the identity yields, for any $K$,
\[a_i\le\sum_{j\in K}h_{ij}
       +\sum_{j\notin K}\bigl(b_j-\sum_{p\ne i}\ell_{pj}\bigr),\]
which is (H) for $I=\{i\}$. Swap the decompositions for singleton $K$.
Empty cases have nonpositive right-hand side. A full-row-set
inequality is the sum, over its columns, of the valid singleton-column
inequalities with all rows; the full-column-set case is dual.
Only two-by-two rectangles remain.

Two distinct two-by-two rectangles cannot both strictly violate (H).
If they share their column set, the sum of capacities is the capacity
of all rows on those columns plus that of their common row; the valid
full-row and singleton-row inequalities bound this by the sum of the
two required right sides. The common-row-set case is dual. If both
sets differ, their capacity sum covers the full common row and full
common column, counting the common cell twice. It is at least the
common supply plus common demand, again exactly the sum of the two
right sides. Thus at most one Hall rectangle fails.

We choose the overflow cell certified by the following determinant argument. Multiply
each block $D[B_j,A_i]$ of the invertible represented matrix by a formal
variable $t_{ij}$. Its determinant is a nonzero polynomial since its
value at all ones is $\det D\ne0$. Any nonzero coefficient exponent
vector $x^0$ has the required row/column totals and
\[\ell_{ij}\le x^0_{ij}\le\rho_{ij}.\tag{D}\]
The upper degree bound follows from the block rank. For the lower
bound, setting $t_{ij}=0$ leaves a kernel of dimension at least
$d_{ij}$: source vectors whose image lay only in $P_j$ still vanish.
It also leaves rank at most $r-e_{ij}$: the $B_j$ rows then see only
the other source groups, whose block rank is $b_j-e_{ij}$.
Scaling the other whole blocks preserves these assertions over the
rational function field. The determinant's vanishing order is at
least each nullity, proving (D) over every field, including finite fields.

If a rectangle fails, $x^0-\ell$ must overflow its old capacity at some
cell $(i,j)$ inside that failed rectangle, where
$\rho_{ij}>h_{ij}=\sigma_{ij}$. Increase only that residual capacity
by $m$. This repairs the sole failed inequality: its required right side
is at most $m$, and every other inequality was already valid. Thus all
Hall inequalities now hold, so an integer
transport exists with only that cell potentially overflowing. For its
two exceptional triples the capacities are
\[c=r-a_i-b_j+\sigma_{ij},\qquad d=\rho_{ij}.\]
Here $d\ge1$. If $c=0$, every other $R_p$ lies in $P_j$, so
$d_{pj}=a_p$ and $\alpha_p=0$ for $p\ne i$. Any two-row rectangle
omitting $i$ has nonpositive required right side; one containing $i$
reduces to the valid singleton-row inequality. No rectangle could
fail. Therefore $c\ge1$ as well.
\end{proof}

\begin{lemma}[One exceptional complementary pair]\label{lem:alternate}
Suppose a formal pairing is safe on every union except possibly
$U,U^c$. Let $p,n$ be its numbers of tokens crossing respectively
from $U$ to $U^c$ and back. Put
$c=\rk(E_U)-b_U$, $d=\rk(E_{U^c})-b_{U^c}$.
If $p>0\Rightarrow c\ge1$ and $n>0\Rightarrow d\ge1$, there is an
order safe on every interval, provided $-d\le p-n\le c$.
\end{lemma}
\begin{proof}
If $p\ge n$, order the crossing signs as $(+,-)^n$ followed by the
remaining $p-n$ plus signs. For $n>p$ use $(-,+)^p$ and remaining
minus signs. Insert neutral tokens anywhere. In the first case the
largest forward height rise is $\max(1,p-n)$ and the largest fall is
one when both types occur. If one type is absent the appropriate bound
is just $|p-n|$ and the opposite bound is zero. The symmetric case is
identical. Interval height differences are precisely the count changes
on $U$; their negatives are changes on $U^c$. All other inequalities
were safe for every subset.
\end{proof}

\begin{proposition}[Pure three-by-three kernel]\label{prop:pg}
Every represented complementary pair with at most three formal source
classes and three formal target classes has a useful interval-count word.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:rectangle} and, if necessary,
Lemma~\ref{lem:alternate}. The total $A$ count gives $-d\le p-n\le c$.
All 64 inequalities now hold on every interval, so
Lemma~\ref{lem:counts} realizes them. A nonempty interval gains a
source-role count absent from $B$, and is nonroot.
\end{proof}
Actual labels on opposite sides may overlap: tag them formally by
source/target role and forget the tags after realization. This proves
proximity in the three-by-three sector by Lemma~\ref{lem:nearest}.
For Theorem~\ref{thm:algorithm}, apply this kernel to the current pair
minor for any given avoiding $Y$. If $r>|F|$, either a nonempty prefix
already avoids $F$, or two of the $r$ forbidden prefix sums agree.
In the latter case the intervening interval has sum $\psi(Y)$.
Realize the chosen count once, lift it, and strictly decrease distance
to $X$. The fixed two palette bounds persist in every new pair minor.
All choices in this procedure can be computed finitely. Compute the
nine block ranks, intersection dimensions and Hall inequalities by exact
linear algebra. If a Hall rectangle fails, expand the determinant used
in (D) by the Leibniz formula, group its finitely many terms by the nine
exponents, and add their signed coefficients in $\F$.
Because $\det D\ne0$, at least one coefficient is nonzero. Choose the
lexicographically first such exponent vector $x^0$, and then the first
overflow cell inside the failed rectangle. This is the safe choice
proved in Lemma~\ref{lem:rectangle}. Solve the resulting integer transport instance and use the
explicit sign order of Lemma~\ref{lem:alternate}.
A matroid-intersection realizer with the prescribed partition quotas
returns actual element IDs; alternatively finite enumeration of bases
with those quotas is an exact realizer by (CF). Thus each iteration
terminates, although this determinant-coefficient method may take
factorial time. No complexity improvement is asserted.

\section{One mixed center and the six-value theorem}
\begin{proposition}[One-center kernel]\label{prop:fit}
Suppose a represented complementary pair has two pure source fibers
$F_0,F_1$, one mixed fiber $F_C=A_C\cup B_C$, and three pure target
fibers $H_1,H_2,H_3$. If $B$ is count-unique, it has a useful
interval-count word with strict forward types
$F_0/F_1\to F_C$, $F_C\to H_j$, and $F_0/F_1\to H_j$.
\end{proposition}
\begin{proof}
Write $R_i=\spn A_i$, $R_C=\spn A_C$, $P_C=\spn B_C$, and
$P_j=\spn B_{H_j}$. The two bases give direct decompositions
\[V=R_0\oplus R_1\oplus R_C=P_C\oplus P_1\oplus P_2\oplus P_3.\]
The own-color block is zero by count uniqueness, so $R_C\subseteq K$,
where $K=\ker\pi$ and $\pi$ is target projection onto $P_C$.
Let $Q_i$ be source projections. On $P_C$,
\[T_0=\pi Q_0,\quad T_1=\pi Q_1,\quad T_0+T_1=\operatorname{Id}.\]
For $m\ge\dim P_C$ the Fitting decomposition is
\[P_C=G_0\oplus G_1,\qquad G_0=\im T_0^m,\quad G_1=\ker T_0^m.\]
Images and kernels stabilize by dimension. Their intersection is zero
since $\ker T_0^{2m}=\ker T_0^m$; rank-nullity proves the direct sum.
$T_0$ is invertible on $G_0$, and $T_1=I-T_0$ is invertible on the
nilpotent $G_1$ by a finite geometric series. No eigenvalues or field
extension are needed. Set $V_i=Q_i(G_i)$ and $k_i=\dim G_i$.
Projection maps $V_0\oplus V_1$ isomorphically onto $P_C$;
$k_0+k_1=b_C$, $k_i\le a_i$.

Project along $V_0\oplus V_1$ onto $K$, calling the map $f$.
The adjusted source groups $f(R_0),f(R_1),R_C$, of dimensions
$a_0-k_0,a_1-k_1,a_C$, form a direct decomposition of $K$, whose target
groups are the three unchanged heads. These are synthetic vectors,
not new physical elements or group labels. Proposition~\ref{prop:pg}
supplies an auxiliary interval-count word; empty source groups are
permitted.

For any original full-fiber union $W$ set
\[q(W)=\begin{cases}
 b_C,&C\in W,\\
 k_0\1_{0\in W}+k_1\1_{1\in W},&C\notin W.
 \end{cases}\]
We claim
\[\rk(W)\ge\rk_{\rm aux}(W)+q(W).\tag{FT}\]
For $p\in P_C$,
$Q_{1-i}(p)=p-Q_i(p)-Q_C(p)\in P_C+R_i+R_C$.
If $C$ is present, this identity places the adjusted union inside the
original union intersected with $K$, and the quotient has dimension
$b_C$. If $C$ is absent and both pure sources are present, their
pivots lie in the original span and their quotient images span $P_C$.
With neither source present the spans are unchanged. With only source
$i$ present, augment its original span by $V_{1-i}$ at cost at most
$k_{1-i}$. Its quotient image is all $P_C$ because it contains
$G_i+G_{1-i}$. The auxiliary span lies in its intersection with $K$.
Thus its dimension is at most $\rk(W)+k_{1-i}-b_C=\rk(W)-k_i$.
These cases prove (FT) for every union.

Restore $k_i$ formal $F_i\to F_C$ tokens. Their maximal contribution
to $W$ is exactly $q(W)$. Insert them anywhere in the auxiliary word.
Deleting them from an interval leaves an auxiliary interval or the
empty selection. Inequality (FT) proves all original count inequalities;
Lemma~\ref{lem:counts} gives actual original witnesses. All completed
arcs are strict in $F_0,F_1,F_C,H_1,H_2,H_3$, so nonempty intervals
are nonroot. Assigning actual endpoints by fiber totals restores the
original counts without assigning labels to synthetic vectors.
\end{proof}

\begin{lemma}[One-incoming center peel]\label{lem:peel}
Suppose a mixed center $C$ receives nonzero target projection only
from one pure source group $R_0$. It can be eliminated by choosing
pivots in $R_0$ projecting isomorphically onto $P_C$. The remaining
source is $R_0\cap\ker\pi$, all other source groups are unchanged,
and restoring $b_C$ formal $0\to C$ tokens transfers any auxiliary
interval-count word, provided its restored type graph is acyclic.
\end{lemma}
\begin{proof}
Invertibility gives $\pi(R_0)=P_C$. Choose a complement of its kernel
inside $R_0$. Every auxiliary union lies in the original span intersected
with $\ker\pi$. Its original quotient image has dimension $b_C$ exactly
when $0$ or $C$ is included, and zero otherwise. The restored tokens
have exactly this maximal contribution. Apply (CF) as in (FT), and use
acyclicity for nonrootness.
\end{proof}

\begin{proposition}[Source-three, total-six kernel]\label{prop:ec}
A represented count-unique complementary pair on at most six actual
fibers has a useful interval-count word if the source uses at most
three fibers. Its dual version holds as well.
\end{proposition}
\begin{proof}
With at most two source fibers use Lemma~\ref{lem:two}; with at most
five fibers use the five-fiber cube. The pure three-by-three case is
Proposition~\ref{prop:pg}. Otherwise the source has three values and
the target at least four. There is a source-only fiber: if all source
fibers were mixed, the earliest mixed fiber in the strict support order
would receive no target-row contribution, contradicting invertibility.
Thus the target has at most five values. For target palette four there
is one mixed center, covered by Proposition~\ref{prop:fit}. For target
palette five there are one pure source, two mixed centers and three
pure targets. Peel the earlier center by Lemma~\ref{lem:peel}: only the
unique pure source can project onto it. The remaining one-center
configuration is covered by Proposition~\ref{prop:fit}, or by
Lemma~\ref{lem:two} if a source disappears. The own block of the later
center remains zero since that source was unchanged; thus this is a
legitimate one-center input. Restoring the earlier tokens leaves the
order pure source, earlier center, later center, pure targets acyclic.
These exhaust the palette profiles at arbitrary rank.
\end{proof}
The source-side conclusion of Theorem~\ref{thm:six} now follows from
Lemma~\ref{lem:nearest}. For the complement-side conclusion use $M^*$
with starting basis $E\setminus X$ and forbidden set $\psi(E)-F$.
Complementation preserves exchange distance and transforms avoidance
correctly. There is no assumption that $\Gamma$ is torsion-free.

\section{Singleton ports: the local factor theorem}
For later gluing every port is a separate singleton count coordinate,
even if physical values coincide elsewhere. We prove:
\begin{proposition}[Three physical classes, three ports]\label{prop:ports}
Let a represented complementary pair have a count-unique root, at most
three physical classes, and at most three singleton ports. It admits
a useful interval-count word preserving every port membership literally.
\end{proposition}
\begin{proof}
At most five total coordinates are already covered. If either augmented
side has at most three coordinates, Proposition~\ref{prop:ec} or its
dual applies. The residual has three physical values and three ports.
Up to duality there is one source port $u$ and two target ports $h_0,h_1$.
Every physical value occurs on the source, and two or three occur on
the target. Indeed, if the source lacked a physical value its augmented
palette would be at most three. If the target had only one physical
value its augmented palette would also be at most three.

First suppose all three physical values are mixed. In strict support
order the earliest mixed class $C$ can receive target projection only
from the line $\spn u$. Hence $B_C=\{e\}$ is a singleton and every
other element besides $u,e$ is in the hyperplane $\ker\pi_C$.
$A-u$ and $B-e$ are bases there. The restriction deleting $u,e$ has
at most five coordinates and a count-unique root (extend a competing
root count by $e$). Its count cube extends by the formal token $u/e$:
each hyperplane basis extends by either $u$ or $e$. Nonempty counts
are nonroot, and both target ports retain their singleton coordinates.

It remains two mixed classes $C,D$, one pure physical source $Q$, and
the ports. Choose a topological support order. The two pure
sources can be moved first, and the pure heads last, because no arc
enters a pure source or leaves a pure target. Name the earlier mixed
class $C$ and the later one $D$. This choice gives the order
\[F_0=\{u\},\quad F_1=Q,\quad
 F_C=A_C\cup B_C,\quad F_D=A_D\cup B_D,\quad H_0=\{h_0\},\quad H_1=\{h_1\}.\]
In particular $R_D\subseteq\spn(h_0,h_1)$, so $1\le a_D\le2$.
Apply the first Fitting construction to $P_C$ with pure sources
$R_0,R_1$: $T_i=\pi_CQ_i$, $T_0+T_1=I$, stable subspaces $G_i$,
dimensions $k_i$, pivots $V_i=Q_i(G_i)$, and projection $f$ to
$K=\ker\pi_C$. The auxiliary source spaces are
\[f(R_0),f(R_1),R_C,R_D,\]
and the target spaces are $P_D,\spn h_0,\spn h_1$.
\paragraph{The second Fitting elimination.}
The own-$D$ block stays zero: $R_D$ is contained in the head plane,
so has no projection onto $P_D$, and $f$ fixes $R_D$.
In the dual of this auxiliary pair, the pure sources are the two
singleton head lines and the source part of the mixed class $D$;
the pure targets are the duals of the adjusted $R_0,R_1,R_C$.
The own-$D$ block is again zero, since it is the transpose of the
primal zero block. On the mixed target space the two head-source
operators therefore sum to the identity, just as in the first
Fitting step; the mixed source contributes zero there.
Apply the construction of Proposition~\ref{prop:fit} to these operators.
The restored pivot dimensions satisfy $l_0,l_1\le1$ and
$l_0+l_1=a_D\ge1$. At least one head-source line is consumed
completely, so the second auxiliary pair has at most two nonempty
source groups (the mixed source and at most one residual head source).
Lemma~\ref{lem:two} gives it a full cube. The comparison (FT) holds
for every union and every selected subset, so restores this full cube,
not merely an interval word, in the dual auxiliary pair.
Complementing the witnesses gives a full cube in $K$.
This argument also permits a vanished adjusted source.
All restored types are strict in the displayed six-coordinate order:
the new types in the dual become types into $D$ from earlier groups
when complemented back.

For the first restoration define $q(W)$ exactly as in (FT). Unlike the
one-center situation, its cross-source identity contains the extra term
$-Q_D(p)$. The comparison $R(W)\ge R'(W)+q(W)$ is safe unless $C$ is
present, $D$ absent, and exactly one of $F_0,F_1$ is present.
For such a union with source $i$ and $h$ included head lines, its
contamination satisfies
\[\epsilon_W\le\min(a_i-k_i,\ k_{1-i},\ a_D,\ 2-h),\qquad
 R(W)\ge R'(W)+q(W)-\epsilon_W.\tag{PC}\]
Here is a quotient-space justification of all four bounds. Let $S$
be the original span for this union, and $S'$ the adjusted span.
Only $f(R_i)$ can contribute to $(S+S')/S$. For $p\in G_{1-i}$,
the source identity is
\[Q_{1-i}p=p-Q_ip-Q_Cp-Q_Dp.\]
Its first three terms belong to $S$. For any $x\in R_i$, the pivot
subtracted in defining $f(x)$ has one part in $R_i$ and one in
$Q_{1-i}(G_{1-i})$. Hence the image of $S'$ modulo $S$ is contained
in the image of $Q_D(G_{1-i})$ there. This gives the bounds
$k_{1-i}$ and $a_D$. That image lies in the head plane, and its $h$
included independent head lines are already in $S$, giving $2-h$.
Finally the image is generated by $f(R_i)$, of dimension $a_i-k_i$.
Thus $\epsilon_W=\dim((S+S')/S)$ has the asserted bound.
Since $P_C\subseteq S$ and $S'\subseteq K$, rank--nullity gives
$\dim(S\cap K)=\dim S-b_C$ and
$\dim S'\le\dim S-b_C+\epsilon_W$. This is (PC).
Since $a_0=1$, $k_0$ is zero or one. If zero, only the source-0 branch
can lose; if one, only the source-1 branch can lose. The both-head union
is safe. Thus at most three unions remain: that one source with $C$
and zero or one head.

Here is the exact rank refinement that closes them. Set
\[S_0=R_i+R_C+P_C,\quad S'_0=f(R_i)+R_C,\quad
 t=\dim(P_C\cap(R_i+R_C)).\]
The intersection lies in the stable image $G_0$ for $i=0$, since
$T_0p=p$, and in the stable kernel $G_1$ for $i=1$, since $T_0p=0$.
Hence $t\le k_i$ and
\[\Delta=\dim S'_0+b_C-\dim S_0=t-k_i\le0.\tag{PE}\]
The head-empty union is safe. Adding one head line $H_z$ produces
defect $\Delta+g'_z-g_z$, with both gains in $\{0,1\}$. A positive
defect requires $\Delta=0$, $H_z\subseteq S_0$ and
$H_z\not\subseteq S'_0$, and is exactly one. Both single-head unions
cannot fail: then the entire head plane, hence $R_D$, lies in $S_0$;
the cross identity puts all opposite pivots there too. It follows that
$S'_0\subseteq S_0\cap K$, with equality by (PE). A head line in
$S_0\cap K$ would then be in $S'_0$, a contradiction.

\paragraph{The single exceptional complementary pair.}
The reductions (PC) and (PE) serve different purposes. Since the
source port has dimension one, (PC) selects at most one losing source
branch. In that branch (PE) protects the head-empty union; the
both-head union is already safe. Each remaining head-line defect is
at most one. The head-plane argument excludes two positive defects,
leaving at most one failed comparison,
$U=F_i\cup F_C\cup H_z$. Its complement is safe. Thus there is
at most one exceptional complementary pair of unions, not several
independently chosen exceptions. If this failure
occurs, (PC) forces $a_i-k_i\ge1$ and $k_{1-i}\ge1$, while
$t=k_i$. Its two actual capacities satisfy
\begin{align*}
 \rk(E_U)-b_U&=(a_i-k_i)+a_C-1\ge1,\\
 \rk(E_{U^c})-b_{U^c}&\ge a_D+k_{1-i}-1\ge1.
\end{align*}
For the second inequality $R_D+P_D$ has dimension $a_D+b_D$ because
$R_D$ is in the head plane, and $R_{1-i}$ contributes at least
$k_{1-i}$ independent $P_C$ quotient directions. The completed flow
is safe at every other union since its maximum is exactly
$\max_{\rm aux}(W)+q(W)$. Both exceptional capacities are at least
one: $a_i-k_i\ge1$, $a_C\ge1$, $a_D\ge1$, and $k_{1-i}\ge1$.
The total signed change across $U$ equals
$|A\cap E_U|-|B\cap E_U|$, and lies between $-d$ and $c$, where
$c=\rk(E_U)-b_U$ and $d=\rk(E_{U^c})-b_{U^c}$: the basis $A$
satisfies both original rank inequalities. Together with positivity,
these are precisely the conservation and capacity hypotheses of Lemma~\ref{lem:alternate}; it orders the single
exceptional pair without disturbing the safe unions. Count feasibility gives actual witnesses. Strict
types make nonempty counts nonroot, and singleton coordinates force
the literal memberships of each port. Duality handles the other port
orientation and completes the proposition.
\end{proof}

\section{Physical 2-sum trees}
\begin{proof}[Proof of Theorem~\ref{thm:tree}]
We use the standard 2-sum basis rule: a basis is the union of local
bases with exactly one copy of the common port present, followed by
removing that port. This follows from the 2-sum circuit description
\cite[Section 7.1, Proposition 7.1.20]{Oxley2011}.
For a valid basis lift $(X_i)$, write $r_i=\rk N_i$ and
$x_i=|X\cap P_i|$. Orient each tree edge toward its endpoint whose
local basis contains the port. Its indegree at $i$ is $r_i-x_i$.
A tree has at most one orientation with given indegrees: its leaf
edge is forced, and removing it gives induction. Thus a fixed physical
basis has a unique valid lift in the specified decomposition. Existence
comes from the 2-sum basis rule, not from an arbitrary numerical profile.

Choose nearest avoiding $Y$ and take the physical pair minor in
Lemma~\ref{lem:nearest}. Process deletions outside $X\cup Y$ and
contractions of $X\cap Y$ in the corresponding factors while carrying
their $X_i$. Deletion is outside the current source basis; contraction
is inside it. Its surviving port memberships therefore stay fixed.
If a port becomes a loop, split the edge by deleting it there and
contracting it at the other end. For a coloop do the reverse. These
choices agree with the carried source basis and the 2-sum basis rule.
They remove ports and separate a forest without merging physical
grounds or introducing ports. To make the degenerate step explicit,
if the port $p$ is a loop in factor $N_i$, no basis there contains it.
The basis rule forces it into the opposite factor's basis; hence the
same global bases are those of $N_i\setminus p$ and $N_j/p$, glued
at the other ports. If $p$ is a coloop in $N_i$, the corresponding
factors are $N_i/p$ and $N_j\setminus p$.
The carried source basis ensures the forced membership at the opposite
end is possible. Deletions or contractions away from ports commute with
this basis rule. Inductively, at every step the forest gluing describes
all and only the bases of the current global minor, not merely bases
of some other matroid. At the end that global minor is precisely the
physical pair minor $N$. All factor minors remain represented over
their own fields.

Lift the residual complementary pair in this forest. Contract ports
common to the two local bases and delete ports absent from both.
The remaining local pair is complementary; every active port is on
opposite sides at its two endpoints. Its root is count-unique for the
physical value fibers together with separate singleton ports. Otherwise
a same-count competitor fixes all ports, glues with the other local
roots, and yields a different physical basis at the global root sum.
The difference cannot consist only of ports because their singleton
memberships are fixed. This contradicts nearest avoidance.

Apply Proposition~\ref{prop:ports} at each nonzero-rank node. Splice its
local formal pairs across active ports. A target port continues at its
source copy in the neighboring factor. Chains are nonbacktracking walks
on a finite forest: they cannot close or revisit a node, and end at
physical $A$ and $B$ elements. They form a global physical bijection.
Each active edge lies in exactly one chain.

\paragraph{Leaf splice and interval restriction.}
The local chain orders amalgamate by induction on each tree component.
A leaf shares exactly one chain with the remaining tree, namely the
chain using its unique active port. Every other chain through that leaf
is private: without using that port it cannot reach another node.
Amalgamate the remaining nodes first, and insert the leaf's private
prefix and suffix, in their local orders, immediately before and after
the shared chain. This gives exactly the leaf's prescribed order;
restriction to any other node is unchanged because none of the newly
inserted chains occurs there. An isolated node uses its local order.
Concatenate the orders of the forest components.

Restriction to a node is therefore an order-preserving subsequence
with the prescribed local order. If two local chains lie in a global
interval, every local chain between them also lies in that interval.
Thus the restriction is a local interval, or the empty selection;
no claim that local chains are globally consecutive is required.

\paragraph{Physical port cancellation.}
Choose actual local count witnesses for those restricted intervals.
Each singleton coordinate fixes its port's membership, rather than
only its aggregate value. The two copies of an active port belong
to the same global chain, so both are selected or neither is selected.
Their initially opposite memberships therefore remain opposite.
Restore inactive memberships and apply the 2-sum basis rule edge by
edge to glue actual bases. Each active port occurs once as a source
and once as a target; its formal count changes cancel across that
edge. Summing the local physical changes along a chain leaves only
its physical $A$ and $B$ endpoints, exactly the global formal count.
No group value was assigned to any virtual port.

Nonrootness also survives. If the selected chains use any active edge,
the selected-edge subforest has a leaf. Exactly one port flips there,
forcing a physical cardinality change of one; selected internal pairs
do not alter that count. If no active edge is used, a nonempty local
interval gives a nonroot physical witness with ports fixed. Disjoint
physical grounds prevent cancellation of either difference. We have
therefore constructed a useful global interval-count word, and
Lemma~\ref{lem:nearest} proves Theorem~\ref{thm:tree}.
\end{proof}

\section{Scope, further extensions, and assurance}
Theorems~\ref{thm:five}--\ref{thm:tree} are the principal conclusions
of this edition. Represented free-basis tightenings form a separate accepted
extension in the supporting research record; they can produce
nonrepresented matroids and require additional grid/nongrid count
arguments. They are not silently included under the represented
hypotheses here. This edition does not assert their theorem without
those additional proofs.

\paragraph{Relation to prior work.}
Theorem~1.1 of Chen's 22 September 2026 edition proves the proximity
conclusions of Theorems~\ref{thm:five} and~\ref{thm:six} under weaker
hypotheses. Liu--Oki--Xu's zero-cost theorem also covers
Theorem~\ref{thm:tree}'s existence conclusion. Their results must not be
described as open cases. What the present argument supplies is a
specified count-realisation and interval-order construction, including
singleton-port gluing, and the descent procedure of
Theorem~\ref{thm:algorithm}. No improvement over their general algorithms
is claimed. The historical literature screen did not clear the priority
of these existence conclusions; this revision corrects that account.
Chen's later revision \cite[Lemmas 5.2 and 6.1, Theorem 6.2]{Chen2026v2}
also studies specified-count completions and exchange within count
layers. These are relevant constructive prior work, separately dated
from the September proximity theorem; we do not claim that count
completion as a general idea is new. A precise comparison of the
particular transport, Fitting and port-preserving constructions remains
necessary before asserting their originality.

For an extension of this particular count-word method, the remaining
six-value sector has at least four values on each side of a nearest
pair. Its joint middle-cut constraints are not settled here. This is
an open construction question, not an open proximity existence problem.
A failure of a chosen count cube or pivot construction is not a
proximity counterexample.

\paragraph{Proof dependencies.}
The mathematical arguments in this manuscript use ordinary finite
matroid basis, minor, duality and 2-sum facts, integral network-flow
feasibility, and classical multiple symmetric exchange. The new
geometric transport and Fitting arguments are written here. The
supplement maps each result to frozen primary research notes and their
dated AI proof audits. Historical notes retain their original scope
labels; the current claim ledger controls this manuscript's claims.
No computation is load-bearing for an arbitrary-rank theorem here.

\paragraph{Research standard, status and verification.}
The count-realisation and descent results remain provisional analytical
claims supported by the written arbitrary-rank arguments and the recorded
AI proof audits. Finite controls corroborate these arguments; they are not
premises proving the arbitrary-rank claims. No complete proof-assistant
verification is recorded. The current assurance record identifies each
claim's hypotheses, proof dependencies and verification limits.

The author uses the AI Assisted Mathematical Research Public Release
Standard (AIM-R), the author's own published research and verification
protocol, version 2.6~\cite{AIMR26}; citing it does not confer external
certification. The exposition follows the organization and readability
guide~\cite{Readability}.

\paragraph{AI assistance and actual human assessment.}
Codex and ChatGPT (OpenAI) assisted proof development, programming,
writing and checking; ChatGPT supplied focused and follow-up adversarial
AI proof audits of the preceding consolidated manuscript.
Claude (Anthropic) supplied a fresh-context proof and exposition audit
of private Revision~R2 and a focused same-conversation follow-up on the
expanded proof steps in Revision~R3. The supporting report records the
examined editions and limits; the follow-up was not a second independent audit. The author
directed the targets and checks and retains responsibility for release and
corrections. No qualified human mathematical proof examination is recorded.
AI assessment does not demonstrate actual human specialist understanding.
The supporting report identifies the examined editions and findings.

\paragraph{Tools and computational resources.}
The construction assumes exact field arithmetic and zero testing, and
exact group addition and equality. The Python support programs use exact
integer and finite-group arithmetic for bounded count, physical-basis,
torsion and signed-word controls. No solver, accelerator, network or AI
service is required to reproduce them. The tests do not formally verify
the arbitrary-rank transport and Fitting proofs; the report records their
role and the exact commands.

\paragraph{Reproducibility and supporting material.}
The matching archive is
\path{Count_realisation_and_interval_count_descent_v2_support.zip}.
Start with \texttt{README.md}; the subordinate
\emph{Verification and Reproducibility Report} is \texttt{report/REPORT.md}.
The archive contains the identical article PDF, source and reading text,
a current claim ledger and the frozen preceding supplement with its
proof notes and replay programs. Current scopes and literature statements
supersede obsolete historical labels. The concept record is
\url{https://doi.org/10.5281/zenodo.23287421}; the preceding public
edition~0.4 remains at \url{https://doi.org/10.5281/zenodo.23287422}.
The edition date identifies this manuscript; the repository record
supplies its publication date and version DOI.

\paragraph{Reuse and declarations.}
Original contributed material is dedicated under CC0 1.0 Universal;
cited third-party works retain their own rights.

\paragraph{Comments and Corrections.}
Comments, questions and suggested corrections are welcome through
\url{https://tally.so/r/XxVr7O}. Please include the edition and relevant
statement or page. Released editions are preserved and substantive
corrections are linked to the versions they affect. The dated correction
history in \texttt{CORRECTIONS.md} records this attribution repair and its
checks. The author is responsible for responses.

\end{document}